\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Invariant means on spheres, dimension growth and Mazur's rotation problem},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\UCB}{\operatorname{UCB}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\B}{\mathcal B}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hs}[1]{|#1|_2}

\begin{document}
\title[Invariant means on spheres]{Invariant means on spheres, dimension growth and Mazur's rotation problem}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 30, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the proofs, code and text under the contributor's supervision.
Anthropic's Claude found the present form of the results, wrote the proofs, the manuscript, the Lean file and the tests, and searched the literature.
The starting point was an earlier unpublished note on spans of orbits, drafted by OpenAI Codex, which contains a version of Theorem \ref{thm:mazur}(b) under stronger assumptions.
OpenAI Codex reviewed and revised the manuscript, including the diffusion argument, the comparison with the unitary case and the application of invariant renorming.
The paper has not been independently refereed.}

\begin{abstract}
    Let $G$ be a group of surjective linear isometries of a Banach space $Y$ isomorphic to a Hilbert space.
    We show that if the bounded uniformly continuous functions on the unit sphere of $Y$ have no $G$-invariant mean, then finitely many elements of $G$ enlarge every finite-dimensional subspace.
    The dimension of the span of the images under all words of length $N$ is at least $\frac13(1+\kappa)^N$ times the initial dimension, with $\kappa>0$ independent of the subspace.
    In the unitary case the qualitative conclusions follow from results of Bekka and Pestov.
    For norms with both moduli of power type $2$ we couple two diffusions to compare the measures with density proportional to $e^{-\|z\|^2/2}$ on different finite-dimensional subspaces.
    Invariant renorming, following Fang, Hu, Bao and Liu, gives the general case.
    As a consequence, a bounded group on a Hilbert space which preserves a uniformly $C^2$ norm and has almost invariant finite-dimensional subspaces preserves an inner product.
    For Mazur's rotation problem we obtain the following.
    Suppose that a renorming of a Hilbert space is almost transitive and that its square has a second-order expansion at one nonzero point.
    If the norm is not Euclidean, then two isometries already have the expansion property above.
\end{abstract}

\subjclass[2020]{Primary 46B04, 43A07; Secondary 22D10, 46C15, 60J60}
\keywords{Mazur's rotation problem, almost transitive norm, invariant mean, amenable representation, uniformly bounded representation, dimension growth}
\maketitle

\section{Introduction}

Let $G$ be a bounded group of operators on a Hilbert space.
If $G$ is amenable, averaging over $G$ gives an equivalent invariant inner product by the theorem of Day \cite{Da1950} and Dixmier \cite{Di1950}.
Mazur's rotation problem for renormings of a Hilbert space asks for such an inner product when $G$ is the isometry group of an equivalent norm and acts transitively on its unit sphere, see \cite{CaFeRa2022}.
Even for the Euclidean norm in dimension at least three, this isometry group contains a nonabelian free subgroup and is not amenable as a discrete group.
In this paper we average over finite-dimensional subspaces.

All spaces are real, a complex space is regarded as a real one, and groups carry no topology unless we say so.
Let $Y$ be a nonzero Banach space isomorphic to a Hilbert space.
Put $q(y)=\frac12\|y\|^2$ and fix an equivalent Hilbert norm $|\cdot|$ with
\begin{equation}\label{eq:K}
    |y|\le\|y\|\le K|y|\qquad(y\in Y).
\end{equation}
We first assume that there are constants $0<c\le C$ such that
\begin{equation}\label{eq:quad}
    c|u|^2\le q(y+u)+q(y-u)-2q(y)\le C|u|^2\qquad(y,u\in Y).
\end{equation}
This means that $\|\cdot\|$ has moduli of convexity and smoothness of power type $2$.
Orthogonal projections, adjoints and the Hilbert--Schmidt norm $\hs{\cdot}$ always refer to $|\cdot|$.
We write $P_E$ for the projection onto a finite-dimensional subspace $E$.
The space $\UCB(S_Y)$ of bounded uniformly continuous real functions on the unit sphere of $(Y,\|\cdot\|)$ is acted upon by the group $\Iso(Y)$ of surjective linear isometries.
For a subgroup $G$ a \emph{$G$-invariant mean} is a positive functional $m$ on $\UCB(S_Y)$ with $m(1)=1$ and $m(f\circ g)=m(f)$ for $g\in G$.

\begin{theorem}\label{thm:main}
    Assume \eqref{eq:quad} and let $G\subset\Iso(Y)$ be a group without an invariant mean on $\UCB(S_Y)$.
    Then there are $g_1,\dots,g_k\in G$ and $\kappa,\delta>0$ with the following properties.
    \begin{enumerate}
        \item[(a)] For every nonzero finite-dimensional subspace $E\subset Y$ and every $N\ge0$ the subspace
        $$
            E_N=\sum\{g_{i_1}\cdots g_{i_N}E:1\le i_1,\dots,i_N\le k\}
        $$
        satisfies $\dim E_N\ge\frac13(1+\kappa)^N\dim E$.
        \item[(b)] For every such $E$ we have
        $$
            \sum_{i=1}^k\hs{(1-P_E)g_iP_E}^2\ge\delta\dim E.
        $$
        \item[(c)] For every Hilbert space $L$, all orthogonal operators $O_1,\dots,O_k$ on $L$ and every Hilbert--Schmidt operator $A:L\to Y$ we have
        $$
            \sum_{i=1}^k\hs{g_iA-AO_i}^2\ge\delta\hs{A}^2.
        $$
    \end{enumerate}
    The same holds for $g_1^{-1},\dots,g_k^{-1}$, after decreasing $\kappa$ and $\delta$.
\end{theorem}

Only words of length exactly $N$ occur in (a).
If we are free to enlarge the tuple, adjoining the identity gives prefactor $1$ after adjusting $\kappa$.
For a prescribed pair the prefactor cannot be $1$, as we explain in Remark \ref{rem:two}.
Part (c) says that $Y\otimes L$ has no almost invariant vectors for the action of $G$ on the first factor and any orthogonal action on the second one, with one constant for all actions.
It does not need \eqref{eq:quad}.

We call the action of $G$ on $Y$ \emph{amenable} if (b) fails for all finite sets, that is, if for every finite $F\subset G$ and $\varepsilon>0$ there is a finite-dimensional $E\ne\{0\}$ with $\sum_{g\in F}\hs{(1-P_E)gP_E}^2\le\varepsilon\dim E$.
The number $\hs{(1-P_E)gP_E}$ is the Hilbert--Schmidt norm of the map $E\to Y/E$ induced by $g$.
Therefore this notion does not depend on the choice of $|\cdot|$.
If $\|\cdot\|=|\cdot|$, it is the amenability of a unitary representation introduced by Bekka \cite{Bek1990} through an invariant state on the bounded operators, see Remark \ref{rem:bekka}.
Pestov \cite[Theorem 7.6]{Pes2000} proved that a unitary representation is amenable if and only if $\UCB$ of the unit sphere has an invariant mean.
In the orthogonal case even the qualitative growth assertion for a fixed tuple follows by applying these criteria to subgroups generated by differences of words, see Remark \ref{rem:bekka}.
Our argument gives estimates for the same tuple from a uniform increase of functions on the sphere and applies to groups which need not preserve an equivalent inner product.
Corollary \ref{cor:renorm} removes \eqref{eq:quad} from Theorem \ref{thm:main}.
Since the left side of (b) is at most $K^2\sum_i\dim((E+g_iE)/E)$, the $\R G$-module $Y$ is not amenable in the algebraic sense of \cite{Bar2008} either.

The first application concerns smooth norms.
We say that a norm on $X$ is \emph{uniformly $C^2$} if $q$ is twice Fr\'echet differentiable at every $x\ne0$, there are $0<\alpha\le\beta$ with
\begin{equation}\label{eq:hess}
    \alpha\|a\|^2\le D^2q(x)[a,a]\le\beta\|a\|^2\qquad(x\ne0,\ a\in X),
\end{equation}
and for every $a$ the function $x\mapsto D^2q(x)[a,a]$ is uniformly continuous on $S_X$.

\begin{theorem}\label{thm:smooth}
    Let the norm of $X$ be uniformly $C^2$ and let $G\subset\Iso(X)$ be a group whose action on $X$ is amenable.
    Then there is a $G$-invariant inner product $B$ on $X$ with $\alpha\|a\|^2\le B(a,a)\le\beta\|a\|^2$ for all $a\in X$.
\end{theorem}

So a representation which is not similar to a unitary one and is amenable in the above sense preserves no uniformly $C^2$ norm.
Such representations exist, see Section \ref{sec:remarks}.

The second application is to Mazur's problem.
A group $G\subset\Iso(X)$ acts almost transitively if all its orbits on $S_X$ are dense.
We call the norm \emph{Hilbertian} if it is given by an inner product.
We use the following condition at a single point $x_0\in S_X$.
For every $\varepsilon>0$ there are $t>0$ and a bounded symmetric bilinear form $H$ with
\begin{equation}\label{eq:Q}
    |q(x_0+u)+q(x_0-u)-2q(x_0)-H(u,u)|\le\varepsilon t^2\qquad(\|u\|\le t).
\end{equation}
It holds if $q$ has a second-order Taylor expansion at $x_0$, in particular if $q$ is twice Fr\'echet differentiable there.

\begin{theorem}\label{thm:mazur}
    Let $X$ be isomorphic to a Hilbert space, let $G\subset\Iso(X)$ act almost transitively, and suppose that \eqref{eq:Q} holds at some point of $S_X$.
    \begin{enumerate}
        \item[(a)] If $\UCB(S_X)$ has a $G$-invariant mean, in particular if the action of $G$ on $X$ is amenable, then the norm is Hilbertian.
        \item[(b)] If the norm is not Hilbertian, then there are $S,T\in G$ such that the conclusions of Theorem \ref{thm:main} hold with $k=2$ for each of the pairs $(S,T)$, $(S^{-1},T^{-1})$ on $X$ and $(S^*,T^*)$, $((S^*)^{-1},(T^*)^{-1})$ on $X^*$.
        If moreover $X$ is separable, $G$ is closed in the strong operator topology and some orbit is nonmeagre in $S_X$, then $S$ and $T$ can be found in any prescribed strong neighbourhood of the identity.
    \end{enumerate}
\end{theorem}

It is not known whether non-Hilbertian norms as in (b) exist, so the theorem restricts possible counterexamples.
Cabello S\'anchez \cite[Corollary 3.9]{Ca2023} proved that a transitive renorming of a separable Hilbert space is twice G\^ateaux differentiable off the origin, and that a microtransitive renorming is of class $C^2$ there.
Thus \eqref{eq:Q} holds in the microtransitive case, where the recent preprint \cite[Theorem 1]{Hu2026MT} gives Hilbertianity directly.
Churilov \cite[Theorem 15.3]{Ch2026Maz} studies fixed points in the closed convex hull of an orbit of Hessians under transitivity, $C^2$ regularity off zero and coercivity at one point.
Here \eqref{eq:Q} allows the approximating form to vary with the accuracy and only requires control at one point.
Condition \eqref{eq:Q} does not imply by itself that an almost transitive norm is Hilbertian.
For $2<p<\infty$ the space $L_p[0,1]$ is almost transitive \cite{CaFeRa2022} and $q$ is twice Fr\'echet differentiable off the origin, but the space is not isomorphic to a Hilbert space.

In \cite{Bo2026} we counted distinct products of two isometries for an arbitrary non-Hilbertian norm with a comeagre orbit.
The number of products of length $N$ is at least $\dim E_N/\dim E$.
Theorem \ref{thm:mazur} controls their span under the Hilbert space and second-order hypotheses, and only needs almost transitivity for the global conclusion.
It implies for instance that the group generated by $S$ and $T$ has no invariant finitely additive probability on the family of all nonzero finite-dimensional subspaces of $X$ (Corollary \ref{cor:means}).

The proofs rest on two observations.
First, for each finite-dimensional $E$ the probability measure $\mu_E$ on $E$ with density proportional to $e^{-q}$ depends only on the norm, so an isometry maps $\mu_E$ to $\mu_{gE}$.
Second, the quadratic Wasserstein distance satisfies $W_2(\mu_E,\mu_F)^2\le C_0\hs{P_E-P_F}^2$ for subspaces of arbitrary dimensions (Proposition \ref{prop:w2}).
The right side is small compared with $\dim E$ when $E$ is almost invariant, while a function on the sphere that increases under the group action produces an increment proportional to $\dim E$.

\section{Gibbs measures on finite-dimensional subspaces}

Assume \eqref{eq:quad}.
Then $q-\frac c2|\cdot|^2$ and $\frac C2|\cdot|^2-q$ are convex.
At $y$ take subgradients $a,b$ of these two functions, respectively.
Their sum must be $(C-c)y$, the gradient of the sum.
Thus $j(y)=a+cy=Cy-b$ satisfies
$$
    \frac c2|u|^2\le q(y+u)-q(y)-\ip{j(y)}u\le\frac C2|u|^2.
$$
In particular $q$ is Fr\'echet differentiable with gradient $j$, and
\begin{equation}\label{eq:mono}
    \ip{j(u)-j(v)}{u-v}\ge c|u-v|^2,\qquad|j(u)-j(v)|\le C|u-v|\qquad(u,v\in Y).
\end{equation}
The first inequality follows by adding the two lower bounds with the endpoints exchanged.
For the second, $H(z)=q(z)-\ip{j(v)}z$ has its minimum at $v$.
Applying the upper bound at $u$ with increment $-\nabla H(u)/C$ gives
$$
    \frac1{2C}|\nabla H(u)|^2\le H(u)-H(v)\le\frac C2|u-v|^2.
$$

For a finite-dimensional subspace $E\ne\{0\}$ let $\mu_E$ be the probability measure on $E$ with density proportional to $e^{-q}$ with respect to Lebesgue measure, and let $Z_E$ be a random vector with this law.

\begin{lemma}\label{lem:gibbs}
    Let $n=\dim E\ge1$.
    \begin{enumerate}
        \item[(i)] If $g\in\Iso(Y)$, then $gZ_E$ has law $\mu_{gE}$.
        \item[(ii)] The vector $Z_E/\|Z_E\|$ is independent of $\|Z_E\|$, and $\E\|Z_E\|^2=n$.
        \item[(iii)] We have $\E\ip{Z_E}{w}^2\le|w|^2/c$ and $\E\ip{j(Z_E)}{w}^2\le C^2|w|^2/c$ for all $w\in Y$.
        \item[(iv)] The measure $\mu_E$ is stationary for $dX_t=-P_Ej(X_t)\,dt+\sqrt2\,dB_t$ with standard Brownian motion on $E$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    A linear bijection $E\to gE$ maps Lebesgue measure to a multiple of Lebesgue measure, and $q\circ g=q$.
    This gives (i).
    In polar coordinates with respect to $\|\cdot\|$ the measure $\mu_E$ is the product of a probability on the unit sphere of $E$ and the measure with density proportional to $r^{n-1}e^{-r^2/2}$ on $(0,\infty)$, which has second moment $n$.
    We prove (iv) together with the Lipschitz case of the Brascamp--Lieb inequality \cite{BrLi1976} needed for (iii).
    First replace $q|_E$ by its convolution $V$ with a smooth even probability density supported in a ball of radius $\eta$.
    Then $cI\le D^2V\le CI$ and $V\ge q|_E$ by Jensen's inequality.
    Let $\nu$ be the probability with density proportional to $e^{-V}$ and let $T_t$ be the transition semigroup of the diffusion with drift $-\nabla V$ and noise $\sqrt2\,dB_t$ on $E$.

    For a smooth bounded function $f$ with bounded first and second derivatives, $T_tf$ has the same bounds up to a factor locally bounded in time.
    Indeed, for fixed noise the solution depends twice differentiably on its initial point.
    Differentiating the integral equation and applying Gronwall's inequality gives uniform bounds on these derivatives on bounded time intervals, since the drift has bounded first and second derivatives for each fixed $\eta$.
    The semigroup property and It\^o's formula give
    $$
        \partial_t T_tf=L T_tf,\qquad L=\Delta_E-\ip{\nabla V}{\nabla_E\cdot}.
    $$
    Thus $LT_tf$ grows at most linearly, locally uniformly in time.
    Integration by parts gives $\int LT_tf\,d\nu=0$ since $e^{-V}$ has Gaussian decay and $\nabla_E T_tf$ is bounded.
    Hence $\int T_tf\,d\nu=\int f\,d\nu$.

    Solutions driven by the same Brownian motion have distance at most $e^{-ct}$ times their initial distance by strong monotonicity of $\nabla V$.
    Therefore $\operatorname{Lip}(T_tf)\le e^{-ct}\operatorname{Lip}(f)$.
    Comparing two independent points of law $\nu$ shows that $\operatorname{Var}_\nu(T_tf)\to0$.
    By the same integration by parts,
    $$
        -\frac{d}{dt}\operatorname{Var}_\nu(T_tf)
        =2\int|\nabla_E T_tf|^2\,d\nu\le 2e^{-2ct}\operatorname{Lip}(f)^2.
    $$
    Integration gives $\operatorname{Var}_\nu(f)\le\operatorname{Lip}(f)^2/c$.
    Truncation and convolution extend the bound to Lipschitz functions, by convergence in $L^2(\nu)$ without increasing the Lipschitz constant.

    As $\eta\to0$, the normalized densities converge in $L^1$ by Gaussian domination, which also gives convergence of the moments of order at most two of Lipschitz functions.
    The drifts differ from $-P_Ej$ on $E$ by at most $C\eta$.
    With the same starting point and noise the solutions thus differ by at most $C\eta t e^{Ct}$, uniformly in the initial point.
    Passing to the limit for bounded Lipschitz tests proves (iv).
    Finally $z\mapsto\ip zw$ and $z\mapsto\ip{j(z)}w$ are odd and have Lipschitz constants at most $|w|$ and $C|w|$.
    Their means vanish by symmetry, so the limiting variance bound gives (iii).
\end{proof}

\begin{proposition}\label{prop:w2}
    For all nonzero finite-dimensional subspaces $E,F\subset Y$ we have
    $$
        W_2(\mu_E,\mu_F)^2\le C_0\hs{P_E-P_F}^2,\qquad C_0=9C^2/c^3,
    $$
    where $W_2$ is the quadratic Wasserstein distance with respect to $|\cdot|$.
\end{proposition}

\begin{proof}
    Put $d=\hs{P_E-P_F}$.
    If $d=0$ then $E=F$, so suppose $d>0$.
    Take an optimal coupling $(U,V)$ of $\mu_E,\mu_F$ and set $\rho=\E|U-V|^2=W_2(\mu_E,\mu_F)^2$.
    Such a coupling exists by weak compactness of the couplings in finite dimension and lower semicontinuity of the cost.
    Independently take a standard Brownian motion $(B_t)$ on $E+F$.
    Starting at $(U,V)$, solve
    $$
        dU_t=-P_Ej(U_t)\,dt+\sqrt2\,P_E\,dB_t,\qquad dV_t=-P_Fj(V_t)\,dt+\sqrt2\,P_F\,dB_t .
    $$
    The projected noises are standard Brownian motions on the respective subspaces.
    By Lemma \ref{lem:gibbs}(iv) the marginal laws are unchanged, so $\E|U_t-V_t|^2\ge\rho$.
    Its right derivative at zero is nonnegative.
    By It\^o's formula this gives
    \begin{equation}\label{eq:ito}
        \E\ip{P_Ej(U)-P_Fj(V)}{U-V}\le d^2.
    \end{equation}
    Indeed the common noise contributes $2\hs{P_E-P_F}^2$ to the derivative, and the drift term is continuous in expectation at zero by $L^2$ continuity and \eqref{eq:mono}.

    We write
    $$
        P_Ej(U)-P_Fj(V)=\big(j(U)-j(V)\big)-(1-P_E)\big(j(U)-j(V)\big)+(P_E-P_F)j(V).
    $$
    The first term contributes at least $c\rho$ to the expectation in \eqref{eq:ito}.
    For the other two, summing Lemma \ref{lem:gibbs}(iii) over the rows of a finite-rank operator $A$ in an orthonormal basis of its range gives
    $$
        \E|AV|^2\le\hs A^2/c,\qquad \E|Aj(V)|^2\le C^2\hs A^2/c.
    $$
    In the second term $(1-P_E)(U-V)=-(1-P_E)P_FV$, and $(1-P_E)P_F=(P_F-P_E)P_F$ has Hilbert--Schmidt norm at most $d$.
    Thus Cauchy--Schwarz and \eqref{eq:mono} bound its contribution in absolute value by $C\rho^{1/2}c^{-1/2}d$.
    Taking $A=P_E-P_F$ gives the same bound for the third term.
    Consequently
    $$
        c\rho\le2Cc^{-1/2}d\sqrt\rho+d^2,\qquad
        \frac{\sqrt\rho}{d}\le\frac{C+\sqrt{C^2+c^2}}{c^{3/2}}\le\frac{3C}{c^{3/2}}.
    $$
\end{proof}

If $\|\cdot\|=|\cdot|$, then $\mu_E$ is the standard Gaussian measure on $E$ and one can take $Z_E=P_E\xi$ and $Z_F=P_F\xi$ with one Gaussian vector $\xi$ in $E+F$.
The proposition replaces this coupling for other norms.

\section{Functions which increase under a group}

For $f\in\UCB(S_Y)$ let $\hat f(y)=\|y\|^2f(y/\|y\|)$ for $y\ne0$ and $\hat f(0)=0$.

\begin{lemma}\label{lem:hat}
    For $f\in\UCB(S_Y)$ and $\varepsilon>0$ there is $\Lambda$ such that
    $$
        |\hat f(u)-\hat f(v)|\le\varepsilon\|u\|^2+\Lambda|u-v|^2\qquad(u,v\in Y).
    $$
\end{lemma}

\begin{proof}
    The claim is immediate for $u=v$.
    For $u\ne v$ let $0<\rho\le\frac12$ and suppose first that $\|u-v\|\le\rho\|u\|$.
    The normalized vectors have distance at most $2\rho$ and $|\|u\|^2-\|v\|^2|\le3\rho\|u\|^2$.
    If $\omega$ is the modulus of continuity of $f$, the left side is at most $(\omega(2\rho)+3\rho\|f\|_\infty)\|u\|^2$, which is at most $\varepsilon\|u\|^2$ for a suitable $\rho$.
    With this $\rho$ fixed, in the remaining case $\|u\|$ and $\|v\|$ are at most $(1+1/\rho)\|u-v\|$ and the left side is at most $2\|f\|_\infty(1+1/\rho)^2K^2|u-v|^2$.
\end{proof}

\begin{proposition}\label{prop:grow}
    Let $f_1,\dots,f_k\in\UCB(S_Y)$, $g_1,\dots,g_k\in\Iso(Y)$ and $\gamma>0$ satisfy
    \begin{equation}\label{eq:incr}
        \sum_{i=1}^k\big(f_i(g_iy)-f_i(y)\big)\ge\gamma\qquad(y\in S_Y).
    \end{equation}
    Then $g_1,\dots,g_k$ satisfy {\rm(c)} of Theorem \ref{thm:main}, and if \eqref{eq:quad} holds, also {\rm(a)} and {\rm(b)}.
    The same is true for $g_1^{-1},\dots,g_k^{-1}$.
\end{proposition}

\begin{proof}
    The last assertion follows by applying the rest to $\tilde f_i=-f_i\circ g_i$, because
    $$
        \tilde f_i(g_i^{-1}y)-\tilde f_i(y)=f_i(g_iy)-f_i(y).
    $$
    Choose $\Lambda$ in Lemma \ref{lem:hat} for all $f_i$ with $\varepsilon=\gamma/(2k)$.
    By homogeneity \eqref{eq:incr} gives $\sum_i(\hat f_i(g_iy)-\hat f_i(y))\ge\gamma\|y\|^2$ for all $y\in Y$.

    \emph{Part (c).}
    First let $A$ have finite rank and put $M=\operatorname{ran}A^*$.
    Take a standard Gaussian vector $\xi$ in the finite-dimensional space $M+\sum_iO_iM$.
    Both $A$ and $AO_i^{-1}$ vanish on its orthogonal complement and have the same covariance operator $AA^*$ when applied to $\xi$.
    Thus $A\xi$ and $AO_i^{-1}\xi$ have the same law.
    Hence
    $$
        \gamma\E\|A\xi\|^2\le\sum_i\E\big(\hat f_i(g_iAO_i^{-1}\xi)-\hat f_i(A\xi)\big)
        \le\frac\gamma2\E\|A\xi\|^2+\Lambda\sum_i\hs{g_iAO_i^{-1}-A}^2.
    $$
    Since $\E\|A\xi\|^2\ge\E|A\xi|^2=\hs A^2$, we get (c) with $\delta=\gamma/(2\Lambda)$.
    Finite-rank operators are dense in Hilbert--Schmidt norm and the constants are independent of $A$, which proves (c) for arbitrary $L$ and $A$.

    \emph{Parts (a) and (b).}
    Enlarging $\Lambda$ we may assume that $D=kC_0\Lambda\ge2\sum_i\|f_i\|_\infty$.
    For a nonzero finite-dimensional subspace $E$ let
    $$
        \Psi(E)=D\dim E+\sum_{i=1}^k\int\hat f_i\,d\mu_E.
    $$
    Lemma \ref{lem:gibbs}(ii) gives
    \begin{equation}\label{eq:range}
        \tfrac12D\dim E\le\Psi(E)\le\tfrac32D\dim E.
    \end{equation}
    We claim that for all nonzero finite-dimensional $E$ and $F$
    \begin{equation}\label{eq:step}
        \Psi(F)-\Psi(E)\ge\frac\gamma2\dim E-\frac{2K^2D}k\sum_{i=1}^k\hs{(1-P_F)g_iP_E}^2.
    \end{equation}
    Let $n=\dim E$ and $m=\dim F$.
    By Lemma \ref{lem:gibbs}(i) and (ii) we have $\sum_i\big(\int\hat f_i\,d\mu_{g_iE}-\int\hat f_i\,d\mu_E\big)\ge\gamma n$.
    Lemma \ref{lem:hat} with an optimal coupling of $\mu_{g_iE}$ and $\mu_F$ and Proposition \ref{prop:w2} give
    $$
        \int\hat f_i\,d\mu_F\ge\int\hat f_i\,d\mu_{g_iE}-\frac{\gamma n}{2k}-\Lambda C_0\hs{P_F-P_{g_iE}}^2.
    $$
    Here
    $$
        \hs{P_F-P_{g_iE}}^2=m+n-2\tr(P_FP_{g_iE})=m-n+2\hs{(1-P_F)P_{g_iE}}^2.
    $$
    Moreover $P_{g_iE}=g_iP_Eg_i^{-1}P_{g_iE}$, and the isometry $g_i^{-1}$ has norm at most $K$ with respect to $|\cdot|$ by \eqref{eq:K}.
    So the last Hilbert--Schmidt norm is at most $K\hs{(1-P_F)g_iP_E}$.
    Summing over $i$ we see that the terms with $m-n$ add up to $-D(m-n)$, which cancels the change of $D\dim$ in $\Psi$.
    This proves \eqref{eq:step}.
    It is important here that the coefficient of $m-n$ is exact, since $m<n$ is allowed.

    For $F=E$ the left side of \eqref{eq:step} vanishes, and we get (b) with $\delta=k\gamma/(4K^2D)$.
    For $F=\sum_ig_iE$ the sum on the right vanishes, and \eqref{eq:range} yields $\Psi(F)\ge(1+\kappa)\Psi(E)$ with $\kappa=\gamma/(3D)$.
    Iterating and using \eqref{eq:range} again we obtain $\frac32D\dim E_N\ge(1+\kappa)^N\frac12D\dim E$, which is (a).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
    Let $V$ be the linear span of the functions $f\circ g-f$ with $f\in\UCB(S_Y)$ and $g\in G$.
    If $\inf h\le0$ for every $h\in V$, then the functional $h+t\mapsto t$ on $V+\R1$ is well defined and positive.
    It extends to a positive functional on $\UCB(S_Y)$ by the Hahn--Banach theorem, and this is an invariant mean.
    So there is $h\in V$ with $\inf h>0$.
    Including the coefficients in the functions $f$ we see that $h$ has the form \eqref{eq:incr}, and Proposition \ref{prop:grow} applies.
\end{proof}

The same argument as in (b) gives a gap for commutators.
It is the form in which amenability of representations is often used.

\begin{corollary}\label{cor:comm}
    Let $g_1,\dots,g_k$ and $\delta$ be as in Theorem \ref{thm:main}{\rm(b)}.
    Then every Hilbert--Schmidt operator $T$ on $Y$ which is positive with respect to $|\cdot|$ satisfies
    $$
        \sum_{i=1}^k\hs{g_iT-Tg_i}^2\ge\frac{\delta^2}{4kK^2}\hs T^2.
    $$
\end{corollary}

\begin{proof}
    For $t>0$ let $E(t)$ be the spectral subspace of $T^2$ for $(t,\infty)$.
    It is finite-dimensional, and $\int_0^\infty\dim E(t)\,dt=\hs T^2$.
    Let $(e_l)$ be an orthonormal basis of eigenvectors with $Te_l=\tau_le_l$, and let $g_{rl}=\ip{ge_l}{e_r}$ for $g=g_i$.
    Then
    $$
        \int_0^\infty\hs{(1-P_{E(t)})gP_{E(t)}}^2\,dt=\sum_{r,l}(\tau_l^2-\tau_r^2)_+|g_{rl}|^2\le\hs{gT-Tg}\,\hs{gT+Tg}
    $$
    by the Cauchy--Schwarz inequality, and the last factor is at most $2K\hs T$.
    Integrating (b) over $t$ and using the Cauchy--Schwarz inequality for the sum over $i$ we get $\delta\hs T^2\le2K\hs T\big(k\sum_i\hs{g_iT-Tg_i}^2\big)^{1/2}$.
\end{proof}

\begin{remark}\label{rem:bekka}
    Suppose $\|\cdot\|=|\cdot|$ and fix a finite tuple generating a group $\Gamma$ with no invariant mean on the sphere.
    We explain what follows already from the unitary theory.
    By \cite[Theorem 7.6]{Pes2000} there is no invariant state on the bounded operators.
    Bekka's F{\o}lner criterion \cite[Theorem 6.2]{Bek1990}, as stated in \cite[(6.4)]{Pes2000}, uses the trace norm of $gPg^{-1}-P$ divided by the rank $n$ of a nonzero finite-rank orthogonal projection $P$.
    For $D=gPg^{-1}-P$ we have
    $$
        \hs D^2=2\hs{(1-P)gP}^2,\qquad
        \hs D^2\le\|D\|_1\le\sqrt{2n}\,\hs D.
    $$
    Small normalized errors on the generators give small errors on every fixed word by telescoping.
    Thus failure of (b) would yield invariant weak$^*$ limit points of the states $B\mapsto\tr(BP)/n$.
    Similarly, failure of (c) would give operators $A$ with $\hs A=1$ and arbitrarily small errors, even allowing $L$ and the $O_i$ to vary.
    Since $\|g_iAA^*g_i^{-1}-AA^*\|_1\le2\hs{g_iA-AO_i}$, the states with densities $AA^*$ would again yield an invariant state.

    To see the consequence for exact lengths, let $W_m$ be the set of positive words of length $m$ in the tuple and put $H_m=\langle W_m^{-1}W_m\rangle$.
    Prefixing both words by the same generator gives $H_m\subseteq H_{m+1}$.
    If each $H_m$ preserved a mean, compactness would give a mean invariant under $H=\bigcup_m H_m$.
    Fix a generator $s$.
    Appending $s$ gives $s^{-1}Hs\subseteq H$, so all forward translates of this mean by $s$ remain $H$-invariant.
    A weak$^*$ limit point of their Ces\`aro averages is invariant under $H$ and $s$, hence under each generator $g_i=s(s^{-1}g_i)$, a contradiction.

    For some $m$ we may therefore apply (b) to the generators $W_m^{-1}W_m$ of $H_m$.
    Write $E_m=\sum_{w\in W_m}wE$.
    For $u,v\in W_m$,
    $$
        \hs{(1-P_E)u^{-1}vP_E}^2
        \le\dim(uE+vE)-\dim E\le\dim E_m-\dim E.
    $$
    Thus $\dim E_m\ge(1+\eta)\dim E$ for some $0<\eta\le1$ independent of $E$.
    Iterating in blocks of $m$ and using $\dim E_{j+1}\ge\dim E_j$ gives (a) with $1+\kappa=(1+\eta)^{1/m}$.
    This argument does not give the direct dependence on the functions in \eqref{eq:incr} obtained in Proposition \ref{prop:grow}.
\end{remark}

\begin{remark}\label{rem:two}
    Two isometries $S,T$ never satisfy $\dim(SE+TE)\ge(1+\kappa)\dim E$ for all $E$ with a fixed $\kappa>0$.
    Put $R=S^{-1}T$ and let $E$ be the span of $u,Ru,\dots,R^{n-1}u$ for some $u\ne0$.
    Then $\dim(SE+TE)=\dim(E+RE)\le\dim E+1$.
    Either $\dim E$ is unbounded as $n$ grows, or $E$ is $R$-invariant for some $n$ and $SE=TE$.
    This rules out prefactor $1$ for the pair in Theorem \ref{thm:mazur}(b).
    For a tuple satisfying Theorem \ref{thm:main}(b), put $F=E+\sum_i g_iE$.
    Each summand in (b) is at most $K^2(\dim F-\dim E)$, by the rank bound and \eqref{eq:K}.
    Hence $\dim F\ge(1+\delta/(kK^2))\dim E$.
    Iteration proves (a) with prefactor $1$ for the enlarged tuple $I,g_1,\dots,g_k$.
\end{remark}

The invariant renorming theorem of Fang, Hu, Bao and Liu \cite[Theorem 3]{FaHuBaLi2026} answers \cite[Problem 3.6]{CaFeRa2022} affirmatively.
Their theorem assumes two invariant norms with the respective modulus bounds.
For bounded groups on Hilbert space we adapt their dyadic argument directly, using the infimum of squared orbit norms for the terminal cost.

\begin{corollary}\label{cor:renorm}
    In Theorem \ref{thm:main} and Proposition \ref{prop:grow} one may omit \eqref{eq:quad}.
    In particular, for a uniformly bounded group on a Hilbert space one may test the absence of an invariant mean on the sphere of any equivalent invariant norm.
\end{corollary}

\begin{proof}
    In Proposition \ref{prop:grow} take $G$ to be the group generated by the given tuple.
    By \eqref{eq:K}, $K^{-1}|x|\le |gx|\le K|x|$ for every $g\in G$.
    The invariant norm $N(x)=\sup_{g\in G}|gx|$ satisfies $|x|\le N(x)\le K|x|$.
    Set $p_0(x)=\inf_{g\in G}|gx|^2$ and
    $$
        p_{j+1}(x)=\inf_{u\in Y}
        \left\{\frac{p_j(x+u)+p_j(x-u)}2-K^{-4}N(u)^2\right\}.
    $$
    Taking $u=0$ gives $p_{j+1}\le p_j$.
    For every $j$ we have $K^{-2}|x|^2\le p_j(x)\le p_0(x)\le|x|^2$.
    Indeed, in the induction for the lower bound the parallelogram law gives an extra $K^{-2}|u|^2$ in the average, which covers $K^{-4}N(u)^2$.
    These finite functions are $G$-invariant by the substitution $u=gv$ at $gx$, and homogeneous of degree two by scaling $u$.
    We do not assume that $p_0$ is convex.
    Instead $h_j(x)=p_j(x)-K^2|x|^2$ is concave.
    For $j=0$ this is an infimum of concave quadratic forms.
    The induction follows since
    $$
        h_{j+1}(x)=\inf_u\left\{\frac{h_j(x+u)+h_j(x-u)}2+K^2|u|^2-K^{-4}N(u)^2\right\}
    $$
    is again an infimum of concave functions of $x$.

    Put $p=\lim_jp_j$.
    Using a fixed $u$ in the recursion and passing to the limit gives the lower bound below, and concavity gives the upper bound.
    $$
        K^{-4}|u|^2\le K^{-4}N(u)^2\le
        \frac{p(x+u)+p(x-u)}2-p(x)\le K^2|u|^2.
    $$
    Thus $p$ is midpoint convex and locally bounded, hence convex.
    Its square root is the gauge of the convex symmetric set $\{p\le1\}$.
    Hence $\|x\|_*=K\sqrt{p(x)}$ is an invariant norm with $|x|\le\|x\|_*\le K|x|$.
    For $q_*=\frac12\|\cdot\|_*^2$ we have \eqref{eq:quad} with $c=K^{-2}$ and $C=K^4$ in the original Hilbert norm.

    The map $r(x)=x/\|x\|$ from the new sphere to the original one has inverse $y\mapsto y/\|y\|_*$.
    Both maps are equivariant and $2K^2$-Lipschitz by the norm bounds and the triangle inequality.
    Composition with $r$ identifies the two spaces of bounded uniformly continuous functions and transports invariant means.
    In \eqref{eq:incr} the functions $f_i\circ r$ give the same $\gamma$ for the same tuple.
    Applying the results in the new norm therefore gives all the assertions with unchanged projections and Hilbert--Schmidt norms.
\end{proof}

\section{Smooth norms and derivations}

\begin{proof}[Proof of Theorem \ref{thm:smooth}]
    Every form $D^2q(x)$ is an equivalent inner product, so $X$ is isomorphic to a Hilbert space.
    For $x,u\in X$ the function $s\mapsto q(x+su)$ is continuously differentiable, because $q$ is differentiable also at $0$, and it is twice differentiable except for at most one $s$.
    By the mean value theorem \eqref{eq:hess} gives $\alpha\|u\|^2\le q(x+u)+q(x-u)-2q(x)\le\beta\|u\|^2$, so \eqref{eq:quad} holds.
    By Theorem \ref{thm:main} there is a $G$-invariant mean $m$ on $\UCB(S_X)$.
    Put
    $$
        B(a,b)=m\big(x\mapsto D^2q(x)[a,b]\big).
    $$
    The function is uniformly continuous by polarization, and \eqref{eq:hess} gives the bounds for $B$.
    Differentiating $q\circ g=q$ twice we get $D^2q(gx)[ga,gb]=D^2q(x)[a,b]$, so $B(ga,gb)=B(a,b)$ by the invariance of $m$.
\end{proof}

More generally, let $Y$ be isomorphic to a Hilbert space and suppose that $G\subset\Iso(Y)$ acts amenably on $Y$.
By Corollary \ref{cor:renorm} there is an invariant mean on $\UCB(S_Y)$.
Suppose that $G$ acts by continuous affine maps on a compact convex set $\mathcal K$ in a locally convex space.
If there is a uniformly continuous equivariant map $S_Y\to\mathcal K$, then $G$ has a fixed point in $\mathcal K$, namely the barycentre of the image of an invariant mean.
We give one more instance.

Let $\lambda$ be an orthogonal representation of a group $\Gamma$ on a Hilbert space $H$.
A \emph{derivation} is a map $d:\Gamma\to\B(H)$ with $d(gh)=d(g)\lambda(h)+\lambda(g)d(h)$.
It is \emph{inner} if $d(g)=T\lambda(g)-\lambda(g)T$ for some $T\in\B(H)$.
A bounded derivation $d$ defines a bounded representation of $\Gamma$ on $H\oplus H$ by upper triangular matrices with $\lambda$ on the diagonal and $d$ above it.
This representation is similar to an orthogonal one if and only if $d$ is inner, see \cite{FeRo2014}.
Ferenczi and Rosendal asked whether $d$ must be inner if $d(g)=L\lambda(g)-\lambda(g)L$ for a homogeneous Lipschitz map $L:H\to H$, see \cite[Problem 3.5]{CaFeRa2022}.
Hamad \cite[Corollary 3.2]{Ha2026Lip} gives a negative answer for the regular representation on $\ell^2(F_\infty)$, even with an implementer real analytic off zero.
This representation is not amenable, since restricting an invariant state to the diagonal multiplication operators would give a left invariant mean on the free group.
The next result concerns amenable representations.

\begin{corollary}\label{cor:der}
    Suppose that $\lambda$ is amenable and that $d(g)=L\lambda(g)-\lambda(g)L$ for $g\in\Gamma$ with a homogeneous Lipschitz map $L$.
    If $L$ is G\^ateaux differentiable at every point of $S_H$ and $x\mapsto\ip{L'(x)a}b$ is uniformly continuous on $S_H$ for all $a,b\in H$, then $d$ is inner.
\end{corollary}

\begin{proof}
    By \cite[Theorem 7.6]{Pes2000} or by Theorem \ref{thm:main} there is an invariant mean $m$ on $\UCB(S_H)$.
    Define $T\in\B(H)$ by $\ip{Ta}b=m(x\mapsto\ip{L'(x)a}b)$.
    Its norm is at most the Lipschitz constant of $L$.
    Differentiating the identity $d(g)x=L(\lambda(g)x)-\lambda(g)L(x)$ in $x$ we get
    $$
        \ip{d(g)a}b=\ip{L'(\lambda(g)x)\lambda(g)a}b-\ip{L'(x)a}{\lambda(g)^{-1}b}\qquad(x\in S_H).
    $$
    Applying $m$ we obtain $d(g)=T\lambda(g)-\lambda(g)T$.
\end{proof}

\section{Almost transitive renormings of a Hilbert space}\label{sec:mazur}

We first make the constants in \eqref{eq:quad} explicit for almost transitive norms.
That such norms have both moduli of power type $2$ is known, see \cite[Theorem 3.8]{Ca2023} and the proof of \cite[Proposition 3.3]{CaFeRa2022}.
We use the same extremal invariant norms.

\begin{proposition}\label{prop:at}
    Let $G\subset\Iso(X)$ act almost transitively and let $|\cdot|$ be a Hilbert norm with $|x|\le\|x\|\le K|x|$ on $X$.
    Then for all $x,u\in X$
    $$
        K^{-2}\|u\|^2\le q(x+u)+q(x-u)-2q(x)\le K^2\|u\|^2.
    $$
    In particular \eqref{eq:quad} holds with $c=K^{-2}$ and $C=K^4$.
\end{proposition}

\begin{proof}
    Let
    $$
        N(x)=\sup_{g\in G}|gx|,\qquad M(x)^2=\inf\Big\{\sum_it_i|g_ix_i|^2:x=\sum_it_ix_i,\ g_i\in G\Big\},
    $$
    where the infimum is over all finite convex combinations.
    Since $K^{-1}\|x\|\le|gx|\le\|x\|$ for $g\in G$, we have
    $$
        K^{-1}\|x\|\le M(x)\le N(x)\le\|x\|\qquad(x\in X).
    $$
    The function $M^2$ is convex, even and homogeneous of degree $2$, hence $M$ is a norm.
    Both $N$ and $M$ are continuous and $G$-invariant.
    By almost transitivity they are constant on $S_X$, so $N=\lambda\|\cdot\|$ and $M=\mu\|\cdot\|$ with $K^{-1}\le\mu\le\lambda\le1$.

    For $g\in G$ the parallelogram law gives
    $$
        \begin{aligned}
            |gx|^2&=\tfrac12|g(x+u)|^2+\tfrac12|g(x-u)|^2-|gu|^2\\
            &\le\tfrac12N(x+u)^2+\tfrac12N(x-u)^2-K^{-2}\|u\|^2.
        \end{aligned}
    $$
    Taking the supremum over $g$ and dividing by $\lambda^2\le1$ we get the lower estimate.
    If $x=\sum_it_ix_i$, then $x\pm u=\sum_it_i(x_i\pm u)$ and therefore
    $$
        \begin{aligned}
            M(x+u)^2+M(x-u)^2&\le\sum_it_i\big(|g_i(x_i+u)|^2+|g_i(x_i-u)|^2\big)\\
            &\le2\sum_it_i|g_ix_i|^2+2\|u\|^2.
        \end{aligned}
    $$
    Taking the infimum and dividing by $2\mu^2\ge2K^{-2}$ we get the upper estimate.
\end{proof}

From now on let $X$ and $G$ be as in Theorem \ref{thm:mazur}, with $K$ as above.
For $t>0$, $a\in X$ and $x\in S_X$ put
$$
    f_a(x)=t^{-2}\big(q(x+ta)+q(x-ta)-2q(x)\big).
$$
We suppress $t$ in the notation.
This function belongs to $\UCB(S_X)$, it satisfies
\begin{equation}\label{eq:fa}
    f_{ga}(gx)=f_a(x)\quad(g\in G),\qquad K^{-2}\|a\|^2\le f_a(x)\le K^2\|a\|^2,
\end{equation}
and it depends continuously on $(a,x)$.

\begin{lemma}\label{lem:Hx}
    Let $\varepsilon\in(0,1)$ and let $t$ be as in \eqref{eq:Q}.
    Then for every $x\in S_X$ there is a symmetric bilinear form $H_x$ on $X$ with $|H_x(a,b)|\le4K^2\|a\|\|b\|$ for $a,b\in X$ and
    $$
        |f_a(x)-H_x(a,a)|\le\varepsilon\qquad(\|a\|\le1).
    $$
\end{lemma}

\begin{proof}
    For $x=x_0$ this is \eqref{eq:Q} with $u=ta$.
    For $x=gx_0$ take $H_x(a,b)=H_{x_0}(g^{-1}a,g^{-1}b)$ and use \eqref{eq:fa}.
    For $x$ on the orbit and $\|a\|\le1$, the approximation and \eqref{eq:fa} imply $|H_x(a,a)|\le2K^2$.
    Polarization gives the stated bound for $H_x(a,b)$.
    For a general $x$ choose $g_nx_0\to x$ and take a pointwise convergent subnet of the forms $H_{g_nx_0}$ by compactness of the product of the bounding intervals.
    Bilinearity and both estimates pass to its limit by pointwise convergence and continuity of $f_a$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:mazur}{\rm(a)}]
    By Proposition \ref{prop:at} and Theorem \ref{thm:main} an amenable action has an invariant mean.
    Let $m$ be an invariant mean, and let $\widetilde m$ be a positive extension to all bounded functions on $S_X$.
    We only use invariance on $\UCB(S_X)$.
    Fix $\varepsilon\in(0,1)$ and $t$ as in \eqref{eq:Q}.
    By \eqref{eq:fa} and the invariance of $m$ the function $a\mapsto m(f_a)$ is $G$-invariant.
    It is continuous, because $f_a$ depends on $a$ uniformly continuously on bounded sets, uniformly in $x$.
    Hence it has a constant value $\kappa_\varepsilon\in[K^{-2},K^2]$ on $S_X$.
    The symmetric form $B_\varepsilon(a,b)=\widetilde m(x\mapsto H_x(a,b))$ satisfies $|\kappa_\varepsilon-B_\varepsilon(a,a)|\le\varepsilon$ for $a\in S_X$.
    Let $\varepsilon\to0$ and pass to a limit point $(\kappa,B)$ of $(\kappa_\varepsilon,B_\varepsilon)$.
    Then $B(a,a)=\kappa\|a\|^2$ with $\kappa>0$, so the norm is Hilbertian.
\end{proof}

For (b) we need to know that a plane rotation can increase two norms at once.
This is a consequence of James's theorem on the symmetry of Birkhoff--James orthogonality.

\begin{lemma}[{\cite[Lemma 2.1 and Proposition 2.3]{Bo2026}}]\label{lem:rot}
    If $\dim X\ge3$ and the norm is not Hilbertian, then there are nonzero $x,y\in X$ and $\theta\in\R$ such that the vectors
    $$
        x_1=\cos\theta\,x+\sin\theta\,y,\qquad y_1=-\sin\theta\,x+\cos\theta\,y
    $$
    satisfy $\|x_1\|>\|x\|$ and $\|y_1\|>\|y\|$.
    If $X$ is separable, $G$ is strongly closed and some orbit is nonmeagre, then for every strong neighbourhood $U$ of the identity one can choose them so that there are $r,s>1$ and $S,T\in G\cap U$ with $Sx_1=rx$ and $Ty_1=sy$.
\end{lemma}

For every symmetric bilinear form $H$ we have
\begin{equation}\label{eq:rot}
    H(x_1,x_1)+H(y_1,y_1)=H(x,x)+H(y,y).
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:mazur}{\rm(b)}]
    If $X$ is finite-dimensional, then the closure of $G$ is a compact group which acts transitively on $S_X$, and averaging gives an inner product with constant norm on $S_X$.
    So $\dim X=\infty$.
    Take $x,y,x_1,y_1$ from Lemma \ref{lem:rot} and let $r=\|x_1\|/\|x\|>1$, $s=\|y_1\|/\|y\|>1$.
    Multiplying $x$ and $y$ by one number we may assume that all four vectors have norm at most $1$.
    Let $\eta\in(0,1)$.
    By almost transitivity there are $S,T\in G$ with
    $$
        \|Sx_1-rx\|\le\eta,\qquad\|Ty_1-sy\|\le\eta.
    $$
    In the separable case with the neighbourhood $U$ we take the exact solution from Lemma \ref{lem:rot}.
    Let $\varepsilon\in(0,1)$, let $t$ be as in \eqref{eq:Q}, and let $z\in S_X$.
    By Lemma \ref{lem:Hx}, \eqref{eq:rot} and \eqref{eq:fa}
    $$
        \begin{aligned}
            &f_{Sx_1}(z)+f_{Ty_1}(z)-f_{x_1}(z)-f_{y_1}(z)\\
            &\quad\ge H_z(Sx_1,Sx_1)+H_z(Ty_1,Ty_1)-H_z(x,x)-H_z(y,y)-4\varepsilon\\
            &\quad\ge(r^2-1)H_z(x,x)+(s^2-1)H_z(y,y)-24K^2\eta-4\varepsilon\\
            &\quad\ge(r^2-1)(K^{-2}\|x\|^2-\varepsilon)+(s^2-1)(K^{-2}\|y\|^2-\varepsilon)-24K^2\eta-4\varepsilon.
        \end{aligned}
    $$
    If $\varepsilon$ and $\eta$ are sufficiently small, depending on $K,r,s,\|x\|,\|y\|$, the last expression is at least some $\gamma>0$.
    Since $f_{Sx_1}(z)=f_{x_1}(S^{-1}z)$ and $f_{Ty_1}(z)=f_{y_1}(T^{-1}z)$, we have
    \begin{equation}\label{eq:pair}
        \big(f_{x_1}(S^{-1}z)-f_{x_1}(z)\big)+\big(f_{y_1}(T^{-1}z)-f_{y_1}(z)\big)\ge\gamma\qquad(z\in S_X).
    \end{equation}
    By Proposition \ref{prop:at} and Proposition \ref{prop:grow} the assertions on $X$ follow for both pairs.

    Consider $X^*$ with the action $g\cdot\varphi=\varphi\circ g^{-1}$ of $G$.
    By \eqref{eq:quad} the space $X$ is reflexive and smooth, so the derivative $J=Dq$ maps $S_X$ onto $S_{X^*}$.
    It is injective with a Lipschitz inverse by \eqref{eq:mono}.
    Moreover $J(gx)=g\cdot J(x)$.
    Thus \eqref{eq:pair} holds on $S_{X^*}$ for the functions $f_{x_1}\circ J^{-1}$, $f_{y_1}\circ J^{-1}$ in $\UCB(S_{X^*})$ and the same elements $S^{-1}$, $T^{-1}$ of $G$.
    The function $\frac12\|\cdot\|^2$ on $X^*$ is the convex conjugate of $q$, so it satisfies \eqref{eq:quad} with the constants $1/C$ and $1/c$ with respect to the dual Hilbert norm, and the normalization \eqref{eq:K} is achieved by rescaling.
    Proposition \ref{prop:grow} applies again, and $S^{-1}\cdot\varphi=S^*\varphi$.
\end{proof}

\begin{corollary}\label{cor:means}
    Let $S,T$ be as in Theorem \ref{thm:mazur}{\rm(b)} and let $\Gamma$ be the group generated by them.
    There is no $\Gamma$-invariant finitely additive probability on the family of all subsets of $S_X$, or of the set of all nonzero finite-dimensional subspaces of $X$.
    In particular, the stabilizer in $\Gamma$ of a nonzero finite-dimensional subspace of $X$ has infinite index in $\Gamma$ and is not co-amenable.
    The same is true for $X^*$.
\end{corollary}

\begin{proof}
    In the first case we integrate \eqref{eq:pair} and get $0\ge\gamma$.
    In the second case we let $\sigma_E$ be the law of $Z_E/\|Z_E\|$ and integrate \eqref{eq:pair} with respect to $\sigma_E$.
    Since $\sigma_{gE}$ is the image of $\sigma_E$ under $g$, the functions $F_1(E)=\int f_{x_1}\,d\sigma_E$ and $F_2(E)=\int f_{y_1}\,d\sigma_E$ satisfy $F_1(S^{-1}E)-F_1(E)+F_2(T^{-1}E)-F_2(E)\ge\gamma$ for all $E$.
    An invariant finitely additive probability would again give $0\ge\gamma$.
    An invariant mean on the cosets of the stabilizer of $E$ would give one on the orbit of $E$.
\end{proof}

\section{Remarks and questions}\label{sec:remarks}

\begin{example}
    Let $\pi$ be a bounded representation of a group $\Gamma$ on a Hilbert space $H$ which is not similar to an orthogonal one.
    For the free group on two generators there are many, see \cite{FeRo2014} and the references there.
    Let $\lambda$ be an amenable orthogonal representation of $\Gamma$ on $H'$.
    Then $\lambda\oplus\pi$ is amenable, because almost invariant subspaces of $H'$ can be used.
    An invariant inner product on $H'\oplus H$ would restrict to one on $H$.
    Hence by Theorem \ref{thm:smooth} the space $H'\oplus H$ has no equivalent uniformly $C^2$ norm which is invariant under $\lambda\oplus\pi$.
    If $\lambda$ has a nonzero invariant vector $v$, this is clear without the theorem, since $D^2q(v)$ would be invariant.
    For $\Gamma$ free on two generators and $\lambda$ the representation on $\ell^2(\Z)$ obtained from a surjection $\Gamma\to\Z$ there are no invariant finite-dimensional subspaces in $H'$.
\end{example}

The preprint \cite{OAI2026} asserts that a discrete group is amenable if all its uniformly bounded representations on complex Hilbert spaces are unitarizable.
Using this result, a discrete group is amenable if and only if every uniformly bounded representation on a real Hilbert space preserves an equivalent uniformly $C^2$ norm.
One implication follows from Day and Dixmier.
For the other, add a trivial real summand to the realification of a bounded complex representation.
The Hessian at a nonzero fixed vector yields an invariant real inner product on the original space.
Averaging it with its pullback by multiplication by $i$ gives the real part of an invariant Hermitian inner product, as required in \cite{OAI2026}.

\begin{question}
    Does Theorem \ref{thm:mazur}(a) hold without \eqref{eq:Q}?
\end{question}

Without \eqref{eq:Q} the proof shows only that $m(f_a)$ depends on $\|a\|$ and $t$.

\begin{question}
    Let $\|\cdot\|$ satisfy \eqref{eq:quad} and let $\UCB(S_Y)$ have a $G$-invariant mean.
    Is the action of $G$ on $Y$ amenable?
\end{question}

For orthogonal groups the answer is positive by \cite[Proposition 3.1]{Pes2000} and Bekka's criterion.
By the change of norm in Corollary \ref{cor:renorm}, the question is equivalent to the corresponding one for arbitrary uniformly bounded groups on Hilbert space.

The Lean file verifies \eqref{eq:rot} and the quadratic increment for exact identities $Sx_1=rx$ and $Ty_1=sy$, and the supremum estimate for $N$ in Proposition \ref{prop:at}.
It derives (a) assuming a potential satisfying \eqref{eq:range} and the increase in \eqref{eq:step} for $F=\sum_i g_iE$, with $\Psi(0)=0$.
The coupling, the construction of the potential, invariant renorming and the approximation in Theorem \ref{thm:mazur}(b) are outside the formalization.

\end{document}